\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,graphicx,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Retrieval after compression},
pdfsubject={Classical and quantum random access codes}}
\newcommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{2pt}}
\renewcommand{\texttt}[1]{\textsf{#1}}
\newtheorem{theorem}{Theorem}
\theoremstyle{definition}
\newcommand{\E}{\mathbb E}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Retrieval after compression of independent bits\par}
\vspace{.42em}
{\large The cost of asking for several distinct coordinates at once\par}
\vspace{.48em}
{\normalsize\bfseries Kunal Tyagi}\quad{\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.25em}
{\small 1 January 2027}
\end{center}
\begin{abstract}
After compressing a word of independent fair bits, a reader names a subset of coordinates and asks for their parity or their entire tuple. At any fixed interior storage rate, classical messages and quantum states have the same optimal exponential rates for both tasks at every relative subset size. The two rates change form at different fractions. In the tuple problem we also determine a Gaussian transition through the dimension bound, with a logarithmic shift. The normalized success tends to one half at the threshold. For smaller queries we quantify the cost of distinct addresses and prove a further logarithmic correction for classical tuples, for arbitrary classical parity tables through order \(n^{1/20}\), and for a single query bit in quantum memory. A deterministic classical encoder attains both exponential rates simultaneously. The converses allow noncommuting measurements. The model permits unrestricted preprocessing and one query without preshared entanglement.
\end{abstract}

\section{Storage model}\label{storage-model}

A word \(X\in\{-1,1\}^n\) has independent fair entries. Before seeing a query, a machine sends one of at most \(2^m\) messages. A more general machine may send a density matrix on a Hilbert space of dimension at most \(2^m\). Once given an unordered \(t\)-subset \(S\subseteq[n]\), the receiver performs one unrestricted measurement. Consider either of the following scores.

\begin{itemize}
\tightlist
\item
  \textbf{Parity bias} is twice the probability of correctly returning \(\prod_{i\in S}X_i\), minus one.
\item
  \textbf{Tuple success} is the probability of correctly returning every selected letter, in increasing address order.
\end{itemize}

For a product of signs the parity convention is the usual one obtained by mapping a bit \(x\) to \((-1)^x\). The receiver gets no original symbols. Queries are fixed independently of public coins and are not chosen by inspecting the message. Query error may be averaged over uniform subsets, or maximized over each fixed subset with probability taken over the original word and any coins. We also allow the stronger requirement that the success guarantee hold for every word and every query when independent public coins are available. These are individual-query guarantees. A quantum message need not be reusable. No pre-shared entangled system is allowed and no auxiliary input-dependent memory is free.

Write \(B_{nmt}\) and \(P_{nmt}\) for the two optimal scores, optimized separately under one of these conventions. The assertions below hold for both classical and quantum memory. In the first two conventions they hold even for a deterministic classical encoder and decoder. The worst-input assertion uses public randomization. The shared description, preprocessing, computation and hardware required to implement a code are not charged.

\section{Results and interpretation}\label{result-and-interpretation}

Let \(R=m/n\), \(M=2^m\), \(H(x)=-x\ln x-(1-x)\ln(1-x)\) with \(0\ln0=0\). Use natural logarithms unless a base is indicated. Throughout, \(R\) lies in a fixed compact subinterval of \((0,1)\). Define
\[
 H(\delta)=(1-R)\ln2,\quad 0<\delta<1/2,\qquad
 a=1-\delta,\quad z=1-2\delta,\quad \ell=\ln(a/\delta).
\]
The distance \(\delta n\) is the leading radius of a Hamming ball holding a fraction \(1/M\) of the cube. It determines two different transitions.

\begin{theorem}[All relative query sizes]\label{th:macro}
Suppose \(R\to R_0\in(0,1)\), \(t/n\to\alpha\in[0,1]\). In the following limits evaluate \(R,\delta,a,z\) at \(R_0\). Then
\begin{align}
 \lim n^{-1}\ln P_{nmt}
 &=\begin{cases}
 a\ln a+(1-\alpha)\ln(1-\alpha)-(a-\alpha)\ln(a-\alpha),&\alpha<z,\\
 (R-\alpha)\ln2,&\alpha\ge z .
 \end{cases}\label{eq:tuple}
\end{align}
Put \(b=\min(\alpha,1-\alpha)\) and \(b_c=1/2-\sqrt{\delta a}\). For \(0<b<b_c\) let \(y\) be the smaller root of \((1-b)y^2-zy+b=0\). Then
\begin{equation}\label{eq:par}
 \lim n^{-1}\ln B_{nmt}
 =\begin{cases}
 0,&b=0,\\
 a\ln(1+y)+\delta\ln(1-y)-b\ln y-H(b),&0<b<b_c,\\
 (R\ln2-H(b))/2,&b_c\le b\le1/2 .
 \end{cases}
\end{equation}
A single deterministic classical encoder attains both log rates simultaneously, uniformly in subset size and for every fixed subset under the uniform source. The upper bounds allow arbitrary quantum measurements.
\end{theorem}

The tuple curve has matching first derivatives at \(z\). Its second derivative jumps from \(-\delta/[(1-\alpha)(a-\alpha)]\) to zero. The matching log rates in Figure~\ref{fig:rates} allow different prefactors. A closer look near this transition gives the following result, using the \emph{actual} rate at each length.

\begin{theorem}[Tuple transition]\label{th:crit}
Write \(Q=P_{nmt}/2^{m-t}\). For \(|t-zn|=O(\sqrt n)\),
\begin{equation}\label{eq:crit}
 Q=\Phi\left(\frac{t-zn+\ell^{-1}\ln n}{\sqrt{n-t}}\right)
 +O\left(\frac{1+\ln\ln n}{\sqrt n}\right),
\end{equation}
where \(\Phi\) is the standard normal distribution function. The classical error is \(O(n^{-1/2})\). For \((t-zn)/\sqrt n\to+\infty\) both optima have \(Q\to1\), with exponentially small error when \(t\ge zn+cn\) for fixed \(c>0\). In particular \(Q\to1/2\) at \(t=\lfloor zn\rfloor\).
\end{theorem}

\begin{theorem}[Fewer than a linear number of addresses]\label{th:fine}
For \(1\le t=o(n)\) define
\[
 D_B=t\ln z-(z^{-2}-1)\frac{t(t-1)}{2n},\qquad
 D_P=t\ln a-\frac{\delta}{a}\frac{t(t-1)}{2n},
 \qquad E_t=t^3/n^2+t/n .
\]
With constants depending only on the rate interval,
\begin{align}
 D_B-\frac{t\ln n}{nz\ell}-O(E_t)&\le\ln B_{nmt}\le D_B+O(E_t),\label{eq:bfine}\\
 D_P-\frac{t\ln n}{2na\ell}-O(E_t)&\le\ln P_{nmt}\le D_P+O(E_t).\label{eq:pfine}
\end{align}
The lower expressions give the actual log scores up to \(O(E_t)\) for classical tuples throughout this range, for arbitrary classical parity tables through \(t\le n^{1/20}\), and for both quantum tasks at \(t=1\). One deterministic nearest-center book attains both lower bounds. The parity statements also hold at query size \(n-t\), with the same right sides.
\end{theorem}

The first correction measures sampling without replacement. When \(t/\sqrt n\to c\), the ratios to \(z^t,a^t\) tend to \(\exp[-(z_0^{-2}-1)c^2/2]\) and \(\exp[-\delta_0 c^2/(2a_0)]\) at a limiting interior rate. The denominators use the actual rates. For fixed \(t\), a target parity error \(D\in(0,1/2)\) requires limiting rate \(1-H((1-(1-2D)^{1/t})/2)/\ln2\), by monotonicity. The second correction measures the finite size of the covering ball. It exceeds the displayed remainder when \(t=o(\sqrt{n\ln n})\). An interval between an upper and a lower estimate does not demonstrate a quantum advantage.

\begin{figure}[!b]
\centering
\includegraphics[width=\linewidth]{rates.pdf}
\caption{Optimal logarithmic scores at rate \(1/2\). The left panel shows the tuple transition near \(.780\) and the parity transitions near \(.187\) and \(.813\). On the right, the tuple probability is divided by \(2^{m-t}\). The curves bound a classical construction and the quantum optimum at \(n=4096\). The limiting value at the origin is one half. The shift in the threshold measured in addresses is of order \(\ln n\).}\label{fig:rates}
\end{figure}

\paragraph{Complement queries.}
For either storage model, an extra classical bit recording \(\prod_i X_i\) turns a parity answer on \(S\) into one on \(S^c\). In a quantum message it doubles dimension by a classical register. Thus
\[
 B_{n,m-1,t}\le B_{n,m,n-t}\le B_{n,m+1,t}.
\]
The transformation preserves all three criteria. Perturbing \(m\) by one changes the expressions of Theorem~\ref{th:fine} by \(O(t/n)\) by differentiation on an enlarged interior interval. At query size \(n\) parity is exact with one bit. A shared book can reserve this bit to serve both ends of the range.

\paragraph{Guide to the proofs.}
Sections~\ref{from-a-measurement-to-one-scalar-moment}--\ref{optimizing-the-moment-order} give the sublinear upper bounds. Section~\ref{sec:book} gives their common classical construction. Section~\ref{sec:quant} proves the one-letter correction. Sections~\ref{sec:pool}--\ref{sec:univ} handle the two transitions and the simultaneous encoder. Appendix~\ref{app:tables} proves the finite-size parity converse against arbitrary classical tables.

\section{From a measurement to one scalar moment}\label{from-a-measurement-to-one-scalar-moment}

The underlying tasks go back at least to Ben-Aroya, Regev and de Wolf {[}1{]}. Wullschleger {[}2{]} proves exponential decay for tuple retrieval below full storage. Dupuis, Fawzi and Wehner {[}3, Section IV.C{]} obtain a bound involving the same binary-entropy threshold with a square-root loss and a polynomial factor. Doriguello and Montanaro {[}4, Theorem 24{]} already give the covering construction and a Krawtchouk expression for parity. Here we seek matching rates for every relative size and finite-size corrections for small queries. In particular, the classical rate for predicting one bit and the use of Hamming shells have long precedents.

Akibue et al.~{[}5, Proposition 3{]} use a trace comparison for the one-letter problem. Here the characters of overlapping subsets are dependent. We count even occurrences in their products and apply a related argument to every Fourier coefficient of a whole-tuple measurement.

Fix a decoder and all public coins. Denote the Hilbert dimension by \(d\) and the message state at \(x\) by \(\rho_x\). A binary parity measurement has a Hermitian contraction \(A_S\) obtained as the difference of its two positive effects. For the tuple problem let \(M_{S,y}\) be its positive effects, with \(\sum_y M_{S,y}=I_d\). Define the score operators

\[
L(x)=\binom nt^{-1}\sum_{|S|=t}\chi_S(x)A_S,\qquad
G(x)=\binom nt^{-1}\sum_{|S|=t} M_{S,x_S},
\quad \chi_U(x)=\prod_{i\in U}x_i.
\]

The average parity bias is \(\mathbb E\operatorname{Tr}(\rho_X L(X))\). The analogous expression for the tuple is its average success. For the following finite-size bound let \(W\) be binomial with parameters \(n,1/2\), and define

\[
K_t(w)=\binom nt^{-1}\sum_{j=0}^t(-1)^j\binom wj\binom{n-w}{t-j},
\qquad
F_t(w)=\frac{\binom{n-w}t}{\binom nt}.
\]

Here \(K_t\) is a \textbf{normalized} Krawtchouk polynomial. In particular \(K_t(0)=1\).

\noindent\textbf{Lemma 1.} For every positive even integer \(p\),

\[
 B_{nmt}\le \left(2^m\mathbb E |K_t(W)|^p\right)^{1/p},\qquad
 P_{nmt}\le \left(2^m\mathbb E F_t(W)^p\right)^{1/p}.
\]

The tuple inequality also holds for positive odd integers.

\textbf{Proof.} The expected score is at most the expected operator norm, bounded by \((\mathbb E\operatorname{Tr}L(X)^p)^{1/p}\) for parity. For the tuple use \(G(X)\succeq0\). No assumption that the measurements commute is needed.

Expand the parity power. The expectation of the product of the \(p\) characters is one exactly when every coordinate occurs an even number of times. Otherwise it is zero. Each surviving ordered product of contractions has trace of absolute value at most \(d\). Replacing every \(A_S\) by the scalar one therefore bounds the trace moment by \(d\) times the corresponding scalar moment. The scalar score for a word with \(w\) minus signs is \(K_t(w)\).

For the tuple use the operator-valued expansion

\[
 M_{S,x_S}=2^{-t}\sum_{U\subseteq S}\chi_U(x)A_{S,U},\qquad
 A_{S,U}=\sum_{y\in\{-1,1\}^{S}}\chi_U(y)M_{S,y}.
\]

Each \(A_{S,U}\) is a Hermitian contraction, since \(I_d\pm A_{S,U}\) is positive. Again every surviving trace has absolute value at most \(d\). Putting all these coefficients equal to scalar one changes \(M_{S,x_S}\) into \(\prod_{i\in S}(1+x_i)/2\). Its subset average is \(F_t(w)\). This proves the two inequalities, and averaging over public coins preserves them. \(\square\)

\textbf{Odd subset sizes.} For parity with odd \(t\) one may replace \(2^m\) by \(2^{m-1}\) in Lemma 1. Since \(L(-x)=-L(x)\), the expected top eigenvalue equals half the expected spectral diameter. For dimension at least two, convexity gives \(((\lambda_{\max}-\lambda_{\min})/2)^p\le\operatorname{Tr}(L^p)/2\). In dimension one the diameter vanishes. Apply Jensen's inequality and the same trace comparison. This refinement does not affect our remainder.

The argument compares a quantum decoder with the moment of one particular scalar score, with a dimension factor. There is no assertion that the corresponding scalar decoder is pointwise optimal.

\section{Uniform approximation of the two scalar scores}\label{uniform-approximation-of-the-two-scalar-scores}

In this section and the next take \(1\le t=o(n)\). Let \(u=1-2w/n\). In the parity case \(K_t(n-w)=(-1)^tK_t(w)\). In the tuple case \(F_t(w)\) is decreasing in \(w\). Thus both absolute scores are upper bounded by those on the \(u\ge0\) side of the cube at \(|u|\).

For either case use \(f(u)\) and \(b(u)\) as follows.

\begin{center}\small\setlength{\tabcolsep}{8pt}\begin{tabular}{@{}lrr@{}}\toprule
Score & $f(u)$ & $b(u)$\\\midrule
Parity & $u$ & $u^{-2}-1$\\
Tuple & $(1+u)/2$ & $(1-u)/(1+u)$\\
\bottomrule\end{tabular}\end{center}

\noindent\textbf{Lemma 2.} For any fixed \(\gamma>0\) and \(u\in[\gamma,1]\), each scalar score \(T_t(w)\) is positive for all sufficiently large \(n\) and

\[
 \ln T_t(w)=t\ln f(u)-b(u)\frac{t(t-1)}{2n}+O_\gamma(t^3/n^2).
\]

\textbf{Proof for parity.} The generating polynomial of the unnormalized coefficients is \((1+y)^{n-w}(1-y)^w\). Logarithmic differentiation gives \(K_0=1\), \(K_1=u\) and

\[
 (n-j)K_{j+1}=nuK_j-jK_{j-1}.
\]

Write \(r_j=K_j/K_{j-1}\). For \(j\le t\) and \(n\) sufficiently large, induction gives \(r_j\ge\gamma/2\) and \(r_j=u+O_\gamma(j/n)\), since \[
 r_{j+1}=u+\frac{j}{n-j}(u-1/r_j).
\] Substitute the estimate back into the recurrence. It gives \[
 r_{j+1}=u+\frac jn(u-1/u)+O_\gamma(j^2/n^2).
\] Take logs and sum over \(j=0,\ldots,t-1\), with \(r_1=u\). This proves the parity assertion.

\textbf{Proof for tuples.} With \(v=(1+u)/2\), \[
 F_t(w)=\prod_{j=0}^{t-1}\frac{v-j/n}{1-j/n}.
\] Taylor expansion under \(v\ge1/2\) gives the same formula with \(b=1/v-1\). \(\square\)

A coarse estimate is needed near \(u=0\) for parity. For \(0\le u\le\gamma\) let \(c\) be the positive root of \[
 (1-t/n)c^2-\gamma c-t/n=0.
\] The absolute-value recurrence implies \(|K_j|\le c^j\) up to \(j=t\). This uses \(K_0=1\), \(|K_1|\le\gamma\le c\) and induction with \(j/n\le t/n\). Here \(c\to\gamma\) for fixed \(\gamma\). For tuples the bound \(F_t(w)\le((1+\gamma)/2)^t\) holds in the same region.

\section{Optimizing the moment order}\label{optimizing-the-moment-order}

Use the natural-log cost \[
 I(u)=\frac{1+u}{2}\ln(1+u)+\frac{1-u}{2}\ln(1-u).
\] The identity \(I(z)=R\ln 2\) holds by construction, and the binomial point mass at magnetization \(u\) is bounded by \(\exp(-nI(u))\). Let \[
 s_0=\frac{I'(z)}{(\ln f)'(z)}
 =\begin{cases}
 z\,\operatorname{atanh}z&\text{for parity},\\
 (1+z)\operatorname{atanh}z&\text{for tuples}.
 \end{cases}
\] Choose \(p\) to be the nearest positive even integer to \(ns_0/t\). Then \(s=pt/n=s_0+O(t/n)\). The compact rate assumption bounds \(s_0\) above and away from zero.

Consider \[
 \Phi_s(u)=s\ln f(u)-I(u),\qquad 0\le u\le1.
\] For parity put \(\Phi_s(0)=-\infty\). Since \(I''(u)\ge1\) and \(\ln f\) is concave, \(\Phi_{s_0}\) has a unique maximum at \(z\) and is strongly concave. Pick a positive constant \(\gamma\) sufficiently below the smallest allowed \(z\). The region \([0,\gamma]\) contributes an exponentially smaller upper bound to the moment sum. For parity its exponent per letter is at most \(s\ln c\) by the coarse bound from Section 4, and for tuples it is at most \(s\ln((1+\gamma)/2)\). At \(\gamma\downarrow0\) these upper estimates are strictly below \(\Phi_{s_0}(z)\), uniformly by compactness. First choose \(\gamma\) small, then take \(n\) sufficiently large.

On \([\gamma,1]\), Lemma 2 bounds the score term times the exponential binomial estimate by
\[
 \exp\left(n\left[\Phi_s(u)-s\, b(u)\frac{t-1}{2n}\right]+O(t^2/n)\right).
\]
The bracket is the strongly concave \(\Phi_{s_0}\) plus a perturbation of Lipschitz constant \(O(t/n)\). At \(u=z+h\) its increase from \(z\) is at most \(-h^2/2+C(t/n)|h|\le-h^2/4+C^2t^2/n^2\). On an interior neighborhood of \(z\) use Stirling's stronger point mass bound \(C n^{-1/2}e^{-nI(u)}\). The mesh is \(2/n\), so \(\sum_u n^{-1/2}e^{-n(u-z)^2/4}=O(1)\). Outside that neighborhood the exponential gap absorbs the number of summands. Reflection costs at most a factor two. Consequently
\[
 \ln\E |T_t(W)|^p\le n[s\ln f(z)-I(z)]
 -p b(z)\frac{t(t-1)}{2n}+O(1+t^2/n).
\]
Add \(m\ln2=nI(z)\) and divide by \(p\asymp n/t\) in Lemma 1. This gives the upper bounds in \eqref{eq:bfine}--\eqref{eq:pfine} without a logarithm in the remainder.

\section{Nearest centers and the classical tuple bound}\label{sec:book}

Write \(L_0=2^{n-m}\), \(V_j(r)=\sum_{w\le r}\binom jw\), \(r_0=\min\{r:V_n(r)\ge L_0\}\). Elementary type bounds first give \(r_0/n=\delta+O(\ln n/n)\). Adjacent binomial ratios then show \(V_n(r_0)\asymp L_0\asymp\binom n{r_0}\), and \(V_n(w-1)/V_n(w)\le q<1\) uniformly up to \(r_0+cn\) for some small \(c>0\). By Stirling,
\begin{equation}\label{eq:rzero}
 r_0=n\delta+\frac{\ln n}{2\ell}+O(1).
\end{equation}
The shifted radius will be important even though the shifts vanish after division by \(n\).

\subsection{An upper envelope for inconsistent answers}

For the classical version write \(T_{L_0}\) for any \(L_0\) lightest binary words. Then at all \(1\le t\le n\),
\begin{equation}\label{eq:env}
 P^{\rm cl}_{nmt}\le U_{nmt}=L_0^{-1}\sum_{x\in T_{L_0}}F_t(|x|).
\end{equation}
To prove this use coordinate shifts [6]. In one deterministic message cell the number of correct responses to a fixed query is at most its largest fiber with prescribed values there. Simultaneously replace every one at a coordinate \(j\) by zero when the resulting word is absent. Outside the query no fiber sizes change. For queried \(j\) and any fixed pattern on the other queried coordinates, the new zero fiber is the union of the two old fibers on the unqueried bits. Thus the maximum cannot decrease. Repetition terminates by total weight. In a downward closed family the all-zero pattern maximizes every fiber. Averaging over queries gives the sum of \(F_t(|x|)\) over the shifted cell, bounded by its sum over the same number of lightest strings. This envelope is concave in cell size by decreasing increments. Apply Jensen over the \(M\) cells, allowing empty cells. Shifts are made separately because only an upper bound is needed.

For \(t=o(n)\), the fraction of the lightest strings at weight \(r_0-j\) is at most \(Cq^j\). Consecutive ratios give \(F_t(r_0-j)/F_t(r_0)\le e^{Cjt/n}\). Summing relative increments bounds \(U_{nmt}\) by \(F_t(r_0)(1+O(t/n))\).

For general \(t\), set \(N=n-t\), \(D_N\sim\operatorname{Bin}(N,1/2)\), \(d_w=\Pr(D_N=w)\), \(b_w=\Pr(W=w)\). Because \(\binom nw F_t(w)=\binom Nw\), the normalized classical envelope is exactly
\begin{equation}\label{eq:partial}
 \frac{U_{nmt}}{2^{m-t}}=\Pr(D_N<r_0)+\eta\, d_{r_0},\qquad
 \eta=\frac{L_0-V_n(r_0-1)}{\binom n{r_0}} .
\end{equation}

\subsection{A common nearest-center rule}

Draw \(M\) independent uniform centers and send the nearest, breaking ties by first index. Return the selected letters or their product. For each input the nearest distance \(D\) satisfies \(\Pr(D>r)=(1-V_n(r)/2^n)^M\) [7, Theorem 16]. Conditional on \(D\) the locations of errors are uniform. Geometric volume growth gives \(\E(D-r_0)_+=O(1)\), by summing a doubly exponential tail up to \(r_0+cn\) and using monotonicity beyond. For \(t=o(n)\), the relative decrease of \(F_t(w)\) in one step is \(t/(n-w)\) up to that cutoff. For parity, indicating the length by a superscript, flipping one sign gives
\[
 K_t^{(n)}(w)-K_t^{(n)}(w+1)=\frac{2t}{n}K_{t-1}^{(n-1)}(w).
\]
At \(w\le r_0+cn\), the denominator \(K_t^{(n)}(w)\) equals
\((1-t/n)K_t^{(n-1)}(w)+(t/n)K_{t-1}^{(n-1)}(w)\), by removing a positive sign. The ratio lower bound of Lemma 2 gives relative decrease \(O(t/n)\). Both scores at \(r_0\) are at least \(e^{-Ct}\), so even a negative parity contribution beyond the cutoff is negligible. Consequently
\[
 \E K_t(D)\ge K_t(r_0)(1-O(t/n)),\qquad
 \E F_t(D)\ge F_t(r_0)(1-O(t/n)).
\]
Substituting \eqref{eq:rzero} into Lemma 2 gives the lower expressions in Theorem~\ref{th:fine}. In particular the parity coefficient follows from \(1-2r_0/n=z-\ln n/(n\ell)+O(1/n)\) and \((\ln z)'=1/z\). The mixed error \(t^2\ln n/n^2\) is \(O(E_t)\). 

The following bound works for tuples even at linear sizes. Given a specified center agrees with the query at distance \(w\), it wins if all other centers lie farther away. Summing over possible unique winners gives the expected normalized success
\begin{equation}\label{eq:near}
 \bar Q\ge\sum_{w=0}^N d_w (1-V_n(w)/2^n)^{M-1}.
\end{equation}
The loss below \(r_0\) from the factor is at most \(C\sum_{j\ge0}q^j d_{r_0-j}=O(N^{-1/2})\) for \(N\to\infty\). If \(t\ge zn+cn\), split at \(j=cn/4\). The near terms are exponentially small by the binomial tail and the rest by \(q^j\). This also covers bounded \(N\), with \(D_0=0\). At \(t/n=\alpha\le z-c\), the last atom is a fixed fraction of the CDF, and its factor in \eqref{eq:near} is bounded below by a positive constant. Writing \(\psi_\alpha\) for the first branch of \eqref{eq:tuple} and \(\lambda_\alpha=\ln(a/(a-\alpha))\), Stirling in \(2^{m-n}\binom N{r_0}\) yields
\begin{equation}\label{eq:poly}
 \ln P^{\rm cl}_{nmt}=n\psi_\alpha-\frac{\lambda_\alpha}{2\ell}\ln n+O(1)
\end{equation}
on compact subsets of \(0<\alpha<z\), since \(\ln((a-\alpha)/\delta)=\ell-\lambda_\alpha\). At any sequence tending to the transition one may retain just the term \(w=\min(r_0,\lfloor N/2\rfloor)\) in \eqref{eq:near} for the exponent. A cutoff exactly at \(\lfloor N/2\rfloor\) needlessly loses half the mass strictly above the transition.

\subsection{From the random book to every fixed query}

Absolute concentration can obscure an exponentially small tuple score. For a relative estimate, truncate at the first \(r\) with \(V_n(r)\ge n^2 L_0\). Score uncovered words as zero. Put \(p_r=2^{-n}V_n(r)\le C n^2/M\). With probability at least \(1-2^n e^{-n^2}\) there are no misses. Truncation changes each expected score by at most \(e^{-n^2}\). For parity, changing a center affects only its two balls, at cost at most \(4p_r\) in the average. Bounded differences at tolerance \(M^{-1/4}\) and a union bound suffice simultaneously for sublinear orders, since the failure probability per query is at most \(\exp(-c\sqrt M/n^4)\).

For a fixed tuple query \(S\), let \(B_i\) be the radius-\(r\) ball about center \(i\) and \(C_i\) its words matching the center on \(S\), of cardinality \(A=V_N(r)\). Normalize the count of truncated successes by \(MA\). Conditional on center \(i\), the terms \(|B_i\cap C_j|/A\), \(j\ne i\), are independent in \([0,1]\) with mean \(p_r\) by translation invariance. Except with probability \(\exp(-\Omega(n^2))\), all their sums are at most \(K n^2\) simultaneously over \(i,S\), by Chernoff and a union bound with fixed large \(K\). Call these books good.

For two good books differing at indices \(I\), any lost success had a changed winner or lost to a new competitor in \(I\). The first case costs at most \(|I|A\) words. In the second case the new book counts the loss in its overlap sum at the new competitor. Interchanging the books bounds gains. Hence the normalized count changes by at most \((1+Kn^2)|I|/M\). Extend to all books by the infimum over good reference books of their normalized count plus this Lipschitz constant times Hamming distance, clipping to \([0,1]\). The extension agrees on good books, with exponentially small change of mean. Apply bounded differences as above. Finally \(V_N(r)/V_N(r_0)\le V_n(r)/V_n(r_0)=O(n^2)\) by decreasing ratios of the binomial coefficients across dimensions. The original expected success is at least \(cMV_N(r_0)/2^n\) by \eqref{eq:near}. Restoring units, our additive losses are exponentially small relatively. We may intersect the parity and tuple events. Independent uniform public signs applied to the source and undone by the receiver give the worst-word guarantees.

\subsection{Exact finite examples}\label{sec:examples}

The one-coordinate bound for perfect codes appears in Kondo et al.~[8, Theorem 6 and Corollaries 7--8]. Equation~\eqref{eq:env} also treats simultaneous recovery of larger tuples.

\textbf{One stored bit.} For \(m=1\), encode by the nearer of the all-zero and all-one words and return the corresponding constant tuple. Break equal-distance ties toward zero. If \(W\) is binomial with parameters \(n,1/2\), then \(\min(W,n-W)\) has exactly the weight distribution of a uniform word from \(T_{2^{n-1}}\). For even \(n\) this is because the half cube reaches exactly halfway into the middle layer. The mean score therefore equals \(U_{n,1,t}\). Permutation symmetry gives the same score at every fixed query with no shared coins, for all \(t\) simultaneously. A public mask gives the worst-input version.

\textbf{Perfect codes.} Whenever \(2^m\) equal Hamming balls partition the cube, send the containing center. The error vector is uniform on the ball around zero. The score is \(U_{nmt}\) for every fixed query and simultaneously all subset sizes, again with masking for the worst-input guarantee. In particular at \(n=2^h-1\) and \(m=n-h\), the Hamming code has one weight-zero and \(n\) weight-one errors in each ball. It achieves \[
 P^{\rm cl}_{n,n-h,t}=1-\frac{t}{n+1}.
\] Indeed, take as a parity-check matrix all nonzero binary columns of length \(h\). Each possible nonzero syndrome identifies one error location, proving the required partition directly.

\section{A one-letter quantum comparison}\label{sec:quant}

The logarithmic correction is unavoidable even for quantum memory at \(t=1\). To see the binomial prefactor lost by an ordinary moment bound, we use a shifted cubic.

For Hermitian \(A\), a Hermitian contraction \(B\), and \(f\in C^2(\mathbb R)\) with nonnegative convex \(f''\), put \(u(s,x)=\operatorname{Tr} f(A+sB+xI)\). In an eigenbasis of the argument with eigenvalues \(\lambda_i\), the trace derivative gives
\[
 u_{ss}=\sum_{ij}|B_{ij}|^2\int_0^1 f''(\theta\lambda_i+(1-\theta)\lambda_j)\,d\theta
 \le\sum_i f''(\lambda_i)(B^2)_{ii}\le u_{xx}.
\]
For the equality differentiate \(\operatorname{Tr}B f'(A+sB+xI)\) using divided differences, with \(f''\) at repeated eigenvalues. This follows first for polynomials and then by uniform approximation of the second derivative on compact intervals and two integrations. The first inequality averages the endpoints. D'Alembert's formula over the two characteristic triangles gives
\[
 u(1,0)+u(-1,0)\le u(0,1)+u(0,-1).
\]
Indeed the two initial velocity integrals cancel and the source terms integrate \(u_{ss}-u_{xx}\le0\).

For \(L_1=\sum_i X_i A_i\), apply this inequality to one independent sign at a time, replacing each \(A_i\) by the identity. Let \(q=n-2r_0\), \(f(x)=(x-q)_+^3\). Then
\[
 nB^{\rm q}_{nm1}\le q+(\E\operatorname{Tr}f(L_1))^{1/3}
 \le q+\left(M\sum_{j\ge1}(2j)^3 b_{r_0-j}\right)^{1/3}=q+O(1).
\]
The last equality uses \(M b_{r_0}\asymp1\) and geometric ratios. Hence \(B^{\rm q}_{nm1}=z-\ln n/(n\ell)+O(1/n)\), and the one-letter tuple success is \((1+B^{\rm q}_{nm1})/2\). This also checks both coefficients in Theorem~\ref{th:fine}. The proof uses independent signs at each substitution. Overlapping characters cannot simply replace them.

\section{The tuple transition with quantum memory}\label{sec:pool}

\subsection{Pooling positive measurements}

Pad to dimension \(M\). Let \(H_X=2^tG(X)\), \(h(w)=2^tF_t(w)\), so \(b_wh(w)=d_w\). For differentiable \(f\ge0\) with operator-monotone derivative on the nonnegative half-line,
\begin{equation}\label{eq:pool}
 M^{-1}\E\operatorname{Tr} f(H_X)\le \E f(h(W)).
\end{equation}
This is an application of the trace minmax property [9]. For positive semidefinite \(A,B,C\), integrate
\[
 \operatorname{Tr}B f'(A+C+sB)\ge\operatorname{Tr} B f'(A+sB),\quad 0\le s\le1 .
\]
It follows that replacing \(A+B,A+C\) by \(A+B+C,A\) increases the sum of the two traces of \(f\). For fixed other input coordinates \(A\) collects all subsets avoiding coordinate \(i\). In every measurement containing \(i\), assign both effects differing there to the plus answer and zero to the minus answer. The effects remain positive and complete. This realizes the trace comparison simultaneously over all inputs in pairs. After processing all coordinates the operator is \(h(W)I\). This proof uses no simultaneous diagonalization.

A useful test is \(f_\lambda(u)=u-\lambda\ln(1+u/\lambda)\) with \(\lambda>0\). Its derivative is operator monotone by order reversal of inverses, and \(0\le f_\lambda(u)\le\min(u,u^2/(2\lambda))\). For \(\epsilon>0\) maximize \(u-(1+\epsilon)f_\lambda(u)\) at \(u=\lambda/\epsilon\). Functional calculus, \(0\preceq\rho_X\preceq I\), and \eqref{eq:pool} imply
\begin{equation}\label{eq:ceiling}
 Q_{\rm q}\le(1+\epsilon)\E f_\lambda(h(W))+
 \frac{\lambda}{M}[(1+\epsilon)\ln(1+1/\epsilon)-1].
\end{equation}
Indeed the normalized score is \(\E\operatorname{Tr}\rho_X H_X/M\). Take \(r<N\) and \(\lambda=h(r)\). Then
\[
 \E f_\lambda(h(W))\le\Pr(D_N\le r)+\tfrac12\sum_{w>r}d_w h(w)/h(r),
 \qquad\lambda/M=d_r/(M b_r).
\]
Consecutive ratios of \(d_wh(w)\) are \((N-w)^2/((w+1)(n-w))\), decreasing in \(w\). Near \(r_0\) these are bounded below one by a fixed margin when
\(\alpha=t/n>a-\sqrt{a\delta}\) by a fixed margin and \(r_0<N\). Thus the sum is \(O(d_r)\) at \(r=r_0+o(n)\). Taking \(r=r_0,\epsilon=1\) proves the same polynomial order \eqref{eq:poly} for quantum codes on compact subsets of \(a-\sqrt{a\delta}<\alpha<z\).

In a fixed small neighborhood of \(z\), take \(r=r_0+\lceil C_0\ln\ln n\rceil\), so \(M b_r\ge c\ln n\) by the binomial ratios for large \(C_0\). Then \(d_r=O(1/\sqrt n)\). Taking \(\epsilon=n^{-1/2}\) gives \(Q_{\rm q}\le\Pr(D_N\le r_0)+O((1+\ln\ln n)/\sqrt n)\). Equations~\eqref{eq:partial} and \eqref{eq:near} give the classical comparison. Berry--Esseen for the symmetric binomial and \eqref{eq:rzero} now give \eqref{eq:crit}. Above the window \(Q\le1\) by Lemma 1 at \(p=1\), and \eqref{eq:near} supplies the lower bound. This proves Theorem~\ref{th:crit}. At \(t=\lfloor zn\rfloor\) the leading displacement from \(1/2\) is \(\ln n/(\ell\sqrt{4\pi\delta n})\).

\subsection{Real moments throughout the curved branch}

For every real \(p\ge1\) and \(y>0\) we have
\begin{equation}\label{eq:tuplegen}
 P^{\rm q}_{nmt}\le\frac{M^{1/p}}{\binom nt\, y^t}
 \left(\frac{1+(1+y)^p}{2}\right)^{n/p}.
\end{equation}
For \(1\le p\le2\), apply \eqref{eq:pool} to \(u^p\) by operator monotonicity of \(u^{p-1}\) and use \(\binom{n-w}t\le y^{-t}(1+y)^{n-w}\). The same pooling proof would require a different argument for higher powers. We use Schatten norms instead.

For \(p\ge2\), let \(v_{n,t}\) be the supremum of
\((M^{-1}\E\operatorname{Tr}J(X)^p)^{1/p}\) over measurements, where \(J=\binom nt G\). It is one at \(t=0\) and zero outside the permitted range. Splitting on the last sign gives \(A+B,A+C\), with \(A\) an unnormalized score on \(n-1,t\) and \(D=B+C\) one on \(n-1,t-1\) by pooling the queried final sign. Take block diagonal direct sums over the same \(2^{n-1}\) inputs in every term.

Write \(X_0=A+D/2,\ Y_0=(B-C)/2\). The block matrix with diagonal \(X_0\) and off-diagonal \(Y_0\) is positive by the two-point Hadamard transform. King's positive block inequality [10] gives
\[
 \|X_0+Y_0\|_p^p+\|X_0-Y_0\|_p^p
 \le(\|X_0\|_p+\|Y_0\|_p)^p+|\|X_0\|_p-\|Y_0\|_p|^p .
\]
The right side increases in each norm. Since \(-D\preceq2Y_0\preceq D\), \(2Y_0=D^{1/2}K D^{1/2}\) for a contraction on the support. H\"older gives \(\|Y_0\|_p\le\|D\|_p/2\), and \(\|X_0\|_p\le\|A\|_p+\|D\|_p/2\). Divide by twice the common dimension \(2^{n-1}M\). Thus
\[
 v_{n,t}^p\le\tfrac12[(v_{n-1,t}+v_{n-1,t-1})^p+v_{n-1,t}^p].
\]
Induction bounds \(v_{n,t}\) by \(y^{-t}((1+(1+y)^p)/2)^{n/p}\). Bounding the operator norm by the Schatten norm gives \eqref{eq:tuplegen}.

At \(\alpha=t/n\in(0,z)\) choose \(y=\alpha/(a-\alpha)\), \(p=\ell/\ln(1+y)>1\). Then \((1+y)^p=a/\delta\), and the logarithm per coordinate of \(M^{1/p}\) times the bracket power is \(a\ln(1+y)\). Subtracting \(\alpha\ln y+H(\alpha)\) gives precisely \(\psi_\alpha\), with \(O(\ln n/n)\) error by binomial type bounds. At or above the transition use \(P\le2^{m-t}\). This proves \eqref{eq:tuple} with the lower estimates in Section~\ref{sec:book}.

\section{Parity across the cube}\label{sec:par}

For a fixed \(p\ge2\) define \(v_{n,t}\) as in the previous subsection with \(J=\binom nt L(X)\) and \(|J|^p\) in the trace. At the level of this absolute moment complementation is free, because it multiplies \(J\) by \(\chi_{[n]}\). Put \(s=\min(t,n-t)\). The two last-sign values now have the form \(A\pm D\), with degrees \(t,t-1\) on the other coordinates. Apply the unrestricted Schatten Hanner inequality [11, Corollary 1.1] to the two common block sums. For
\[
 F_p(u,v)=\left(\frac{(u+v)^p+|u-v|^p}{2}\right)^{1/p}
\]
we obtain \(v_{n,t}\le F_p(v_{n-1,t},v_{n-1,t-1})\). By monotonicity and homogeneity, for all \(y>0\),
\[
 B^{\rm q}_{nmt}\le M^{1/p}\binom ns^{-1}y^{-s}F_p(1,y)^n .
\]
At \(p=2\) orthogonality gives directly \(B\le\sqrt{M/\binom ns}\). Use this when \(b=s/n\ge b_c\). Below \(b_c\) take the smaller root \(y\) of Theorem~\ref{th:macro} and \(p=\ell/\ln((1+y)/(1-y))\). The function \(y(z-y)/(1-y^2)\) increases to \(b_c\) on \(0\le y\le z/(1+\sqrt{1-z^2})\), where the endpoint gives \(p=2\). Since \((1-y)^p/(1+y)^p=\delta/a\),
\[
 R\ln2/p+\ln F_p(1,y)=a\ln(1+y)+\delta\ln(1-y).
\]
This proves the upper log rates by Stirling, with \(B\le1\) at \(b=0\).

\subsection{Shell scores before the first zero}

For a word with \(w\) minus signs, \(K_t(w)=K_s(w)\) or \((-1)^wK_s(w)\) by complementation. We seek a shell with \(w/n\) strictly between \(\delta\) and \(1/2\) and large absolute score. This is related to classical moment extremality on Hamming spheres [12]. We give details to control the zeros in the second regime.

Suppose first \(s/n\to b<b_c\). Take a fixed \(v>\delta\) sufficiently near the limiting \(\delta\) so \(b<1/2-\sqrt{v(1-v)}\), and \(w=\lfloor nv\rfloor\). At magnetization \(z_w=1-2w/n\) the ratio update of Lemma 2 has larger positive fixed point
\[
 r(x)=\frac{z_w+\sqrt{z_w^2-4x(1-x)}}{2(1-x)},\qquad x=j/n .
\]
It is decreasing, since \(r'=(r^2-1)/(2(1-x)r-z_w)\le0\). The update is increasing in the positive previous ratio. Starting with \(r(0)=z_w\), induction gives \(K_{j+1}/K_j\ge r(j/n)\). Hence the limiting lower log rate is at least the integral of \(\ln r\) from zero to \(b\) with \(z_w\) replaced by \(1-2v\). This equals the curved branch of \eqref{eq:par} with \(v\) in place of \(\delta\). Indeed that expression tends to zero at zero, its derivative in \(y\) vanishes by the quadratic equation and its derivative in \(b\) at fixed root is \(\ln[b/((1-b)y)]=\ln r(b)\). At the endpoint \(p=2,\ y^2=b/(1-b)\) the branches agree. Send \(v\) down to \(\delta\) after taking the lower limit.

\subsection{A spectral argument at and beyond the turning point}

Let \(f_j=\binom nj^{-1/2}\sum_{|S|=j}\chi_S\). These form an orthonormal basis of the symmetric subspace of uniform \(L^2\). Multiplication by \(n^{-1}\sum X_i\) has zero diagonal and consecutive entries \(\sqrt{(j+1)(n-j)}/n\), by toggling one index. At \(f_s\) its spectral measure has mass \(b_w\binom ns K_s(w)^2\) at \(1-2w/n\). Each fixed moment is a sum over returning nearest-neighbor paths from \(s\). If \(s/n\to b\ge b_c>0\), the limiting odd moments vanish and the even moments of order \(2l\) are \(\binom{2l}l[b(1-b)]^l\). These are the moments of \(2\sqrt{b(1-b)}\cos U\) for uniform \(U\) on \([0,\pi]\). Compact support gives weak convergence.

In weight fraction the limiting support begins at \(1/2-\sqrt{b(1-b)}\le\delta\). Every interval \((\delta+\eta,\delta+2\eta)\) for sufficiently small fixed \(\eta>0\) has positive limiting mass. For large \(n\) some shell there has mass at least \(c_\eta/(n+1)\). Thus
\[
 n^{-1}\ln|K_s(w)|\ge(\ln2-H(\delta+2\eta)-H(b))/2-o(1).
\]
Taking \(\eta\downarrow0\) gives the desired lower rate for an available shell, even when individual shells have exact zeros.

\section{One encoder without advance knowledge of the task}\label{sec:univ}

Take \(M'=2^{m-1-\lceil\log_2(n+1)\rceil}\) uniform independent centers. For every input \(x\) and distance \(w\), let \(N(x,w)\) count matches at that exact distance. Some fixed book has
\[
 N(x,w)\le L_w=4(n+\mu_w),\qquad \mu_w=M'b_w
\]
simultaneously. Indeed \(\E e^{N(x,w)}\le e^{(e-1)\mu_w}\) and a union bound suffices.

Choose uniformly one of the \(2n\) nonempty task and size pairs. The message contains a center index, one sign and a tag. The tag is zero for tuples and the selected size for parity. In each branch choose a distance \(w\) and send each matching center with probability \(1/L_w\). A matched parity send uses the sign of \(K_t(w)\). Use the first center and a fair sign on leftover probability, retaining the selected tag. Tuple queries read the center. Parity queries matching the tag use the sign times the center parity. Other parity queries get \(+1\), whose bias on that branch is zero because the tag is independent of the input.

Averaged over uniform words each center contributes exactly its shell integral for every fixed subset. Choosing the best distance in each branch yields
\[
 B_t\ge\frac1{2n}\max_w\frac{\mu_w|K_t(w)|}{L_w},\qquad
 P_t\ge\frac1{2n}\max_w\frac{M'2^{-n}\binom{n-t}w}{L_w}.
\]
For parity the shells above have exponentially large \(\mu_w\) at each fixed slack. For tuples take \(w=\min(\lfloor n\delta'\rfloor,\lfloor(n-t)/2\rfloor)\) where \(H(\delta')=\ln2-\ln M'/n\). Then \(\mu_w\le1\), and the binomial exponent gives \eqref{eq:tuple}. Continuity and a convergent subsequence argument make the two log-rate estimates uniform over all sizes. Empty queries are exact.

Finally freeze the random choices independently for every possible input. The limiting minimum log rates are \(-(1-R_0)\ln2/2\) for bias and \(-(1-R_0)\ln2\) for tuple success. Thus \(2^nB_t^2\) and \(2^n P_t\) are exponentially large uniformly. Hoeffding for the signed scores and multiplicative Chernoff for the indicators give doubly exponentially small failure probabilities for relative loss \(1/n\). Take a union bound over all subsets. This proves the deterministic assertion and completes Theorem~\ref{th:macro}. Public masking gives the worst-word version. The size tag and sign are charged. The construction makes no claim of simultaneous optimal prefactors.

\section{Tests and limitations}\label{tests-and-limitations}

The companion archive contains the verification script and tables. Run the script with assertions enabled. The checks use NumPy and SciPy. No downloaded data, remote APIs or model weights are required. The tested environment was Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0.

\begin{itemize}
\tightlist
\item
  7,084 scalar evaluations by recurrence agreed with direct binomial sums through \(n=21\) to the specified absolute tolerance.
\item
  tiny.csv checks every partition of the cube into two labelled cells up to swapping labels, for \(2\le n\le4\) and every \(1\le t\le n\). For each task and address the decoder is optimized separately given the cell. All 18 exact classical average optima satisfy the moment bounds. This includes 32,768 partitions per task at \(n=4\).
\item
  54 settings at \(n=64,256,1024\) check finite moment bounds by integer powers against the constructive shell bound, using rates \(1/4,1/2,3/4\) and \(t=1,2,\sqrt n\). For a standalone finite lower bound, \(M b_r\ge n+1\) suffices for a covering book since \(2^n e^{-(n+1)}<1\). A public permutation and signs then symmetrize every query. If the scalar parity score is negative, reverse the answer sign. This was needed for the finite check at \(n=64,m=16,t=8\). This less conservative finite choice is used in the tables. The larger threshold in Section~\ref{sec:book} facilitates derandomization.
\item
  There were 608 random matrix moment comparisons in dimension four using reflections for parity and noncommuting positive measurements for the tuple. The largest ratios of normalized trace moment to the scalar reference were 1.0000000000000027 and 0.9450531064, respectively. The first exceeds one at floating-point roundoff scale. These tests exercise Lemma 1 and do not optimize over quantum encoders.
\end{itemize}

A separate classical check evaluated the cell upper inequality for all 262,948 combinations of a family of words on at most four bits and a positive subset size. It used the largest answer fiber separately for every query. In 572 length, rate and subset-size settings through \(n=12\), exact rational random-center expectations were no larger than the finite upper bound. All nine exhaustive one-bit tuple optima agreed with Section~\ref{sec:examples}. These are checks of the finite expressions and do not establish the asymptotic remainders.

The crossover table compares the constructive shell and a moment upper estimate at \(R=1/2\), \(t=\sqrt n\). Values below divide the parity bias by \(z^t\) and the tuple success by \(a^t\). The computation uses half the binomial table and doubles it for the upper estimate, conservative in exact arithmetic. The large-length rows use floating-point recurrences and log-sums, so they are illustrative estimates and not interval certificates.

\begin{center}\small\setlength{\tabcolsep}{4.2pt}\begin{tabular}{@{}lrrrrr@{}}\toprule
$n$ & $t$ & Parity shell & Parity moment & Tuple shell & Tuple moment\\\midrule
256 & 16 & 0.29172 & 0.79827 & 0.65996 & 0.96242\\
4,096 & 64 & 0.55568 & 0.73192 & 0.84059 & 0.94650\\
65,536 & 256 & 0.66631 & 0.72583 & 0.90676 & 0.94135\\
262,144 & 512 & 0.69277 & 0.72652 & 0.92198 & 0.94068\\
Predicted limit &  & 0.72474 & 0.72474 & 0.94006 & 0.94006\\
\bottomrule\end{tabular}\end{center}

The finite estimates need not be monotone, because the nearest even moment changes discretely. The table uses the earlier exact-shell strategy. The nearest-center construction in Section~\ref{sec:book} refines its finite-size estimate. Figure~\ref{fig:rates} uses \eqref{eq:near} and \eqref{eq:ceiling} directly. At \(n=4096,\ m=2048,\ t=3195\) these give normalized bounds of approximately \(.5451\) and \(.5874\). The figure and the table are numerical illustrations. The appendix uses no numerical hypothesis.

Two finite obstructions help explain the methods. For \(n=6, t=2\), summing the 16 largest absolute values of \(\sum_S c_S\chi_S(x)\) gives 96 for a product table and up to 120 for arbitrary signs. Thus simple finite upper-tail domination by product tables fails. Also, with \(A,B,C\) the outer squares of \((1,-3),(1,0),(1,1)\), the sum of cubic traces in the pooling step decreases by three. The appendix checks include 6,432 exact mixed moments, 2,835 completion identities and 448 conditional expansions on 46,080 sign words. Their largest numerical expansion error was below \(1.5\times10^{-12}\).

Three limitations remain. The general quantum logarithmic correction for overlapping queries is open. The parity-table argument has a growing-order cutoff and need not be sharp in its dependence on that order. Finally, the constructions can require exponentially large books or encoder tables. They establish achievable limits for an unrestricted storage interface. They do not give a training algorithm or a one-pass encoder constrained to \(m\) working bits.

\section*{References}
\small\renewcommand{\labelenumi}{[\arabic{enumi}]}\label{references}

\begin{enumerate}
\def\labelenumi{[\arabic{enumi}]}
\tightlist
\item
  A. Ben-Aroya, O. Regev and R. de Wolf. \href{https://arxiv.org/abs/0705.3806}{A hypercontractive inequality for matrix-valued functions with applications to quantum computing and LDCs}. Theorems 2 and 7 in the preprint.
\item
  J. Wullschleger. \href{https://arxiv.org/abs/1012.2291}{Bitwise quantum min-entropy sampling and new lower bounds for random access codes}. Corollary 2.
\item
  F. Dupuis, O. Fawzi and S. Wehner. \href{https://arxiv.org/abs/1305.1316}{Entanglement sampling and applications}. Section IV.C.
\item
  J. F. Doriguello and A. Montanaro. \href{https://arxiv.org/abs/2011.06535}{Quantum random access codes for Boolean functions}. Quantum 5, 402 (2021).
\item
  S. Akibue, R. Raymond, S. Tamaki and K. Teramoto. \href{https://arxiv.org/abs/2606.12700}{Measurement geometry for quantum random access codes. Beyond Nayak bound and toward optimality}. Preprint (2026).
\item
  S. Moran. \href{https://arxiv.org/abs/1211.2980}{Shattering extremal systems}. Master's thesis, 2012. Coordinate down-shifts.
\item
  V. Kostina and S. Verdú. \href{https://arxiv.org/abs/1102.3944}{Fixed-length lossy compression in the finite blocklength regime}. Theorems 15--16.
\item
  R. Kondo, Y. Sato, H. Yano, Y. Maeda, K. Ito and N. Yamamoto. \href{https://arxiv.org/abs/2604.21274}{Random access codes. Explicit constructions, optimality, and classical-quantum gaps}. Theorem 6 and Corollaries 7--8.
\item J. E. Pascoe. \href{https://arxiv.org/abs/2008.05469}{Trace minmax functions and the radical Laguerre--P\'olya class}. Theorem 1.1.
\item C. King. \href{https://arxiv.org/abs/quant-ph/0302069}{Inequalities for trace norms of \(2\times2\) block matrices}. Theorem 1(b), equations (7)--(8).
\item O. Hein\"avaara. \href{https://arxiv.org/abs/2310.03227}{Tracial joint spectral measures}. Inventiones Mathematicae 239, 505--526 (2025). Corollary 1.1.
\item N. Kirshner and A. Samorodnitsky. \href{https://arxiv.org/abs/1909.11929}{A moment ratio bound for polynomials and some extremal properties of Krawchouk polynomials and Hamming spheres}.
\item I. Dinur and K. Golubev. \href{https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.APPROX-RANDOM.2019.40}{Direct sum testing. The general case}. APPROX/RANDOM, 2019.
\end{enumerate}
\normalsize
\clearpage
\appendix
\section{A polynomial range for arbitrary classical parity tables}\label{app:tables}
We prove the unrestricted classical part of Theorem~\ref{th:fine} for \(1\le t\le n^{1/20}\). The main issue is that subtracting a small fraction of signed monomials can swamp an exponentially small score. We first localize large scores using a mixed moment. We then separate the linear part of the defect from the higher degrees on a slice. This avoids dividing a deterministic error bound by \(z^t\). The exponent \(1/20\) is a convenient sufficient choice.

Fix a deterministic table \(c_S\in\{-1,1\}\) for one message, with no consistency requirement across queries. Write
\[
 J=\binom nt,\qquad L=J^{-1}\sum_{|S|=t}c_S\chi_S(X),\qquad
 \beta=\ell/2=I'(z),\quad \tau=t z^{t-1},\quad T=t+\ln n .
\]
Put
\[
 u_* = z^t\left(1-(z^{-2}-1)\frac{t(t-1)}{2n}\right),
 \qquad b_*=u_*-\frac{\tau\ln n}{n\ell}.
\]
We will prove \(\E(|L|-b_*)_+\le C\tau/(nM)\). Summing these excesses over the \(M\) possible messages bounds even the best input-dependent choice. Conditioning on coins does not affect the result. All constants below are uniform over the compact rate interval, and \(T^{18}/n=o(1)\).

\subsection{Cancellation and approximate factorization}

Take \(p\) even within one of \(n z\beta/t\). Sample \(pt\) independent uniform labels in \([n]\), grouped in ordered tuples of length \(t\). Let \(\mathcal E\) require every label to have even multiplicity. Then
\[
 \Pr(\mathcal E)=\E\bar X^{pt}\le C z^{pt}/M,\qquad
 \bar X=n^{-1}\sum_i X_i .
\]
This follows by the Gaussian sum in Section~\ref{optimizing-the-moment-order} with scalar score \(u^t\), since \(t^2/n=o(1)\). Extend each table to ordered tuples by symmetry, setting repeated entries to zero. The expectation of the product of the \(p\) table values times the indicator of \(\mathcal E\) equals \(D^p\E L^p\), where \(D=(n)_t/n^t\) is the within-tuple distinctness probability and \(D^{-p}\le e^{Ct}\).

For two independent tuples, let \(\varepsilon\) be the unconditional probability that their \(2t\) entries are distinct and swapping the first entries changes their sign product. We need
\begin{equation}\label{eq:swap}
 \E L^p\le C\exp(Ct-cn\varepsilon/t^2)z^{pt}/M .
\end{equation}
Test the first \(\lfloor c_1 n/t^2\rfloor\) disjoint consecutive pairs. Given \(\mathcal E\), independent fair choices to perform each swap preserve the joint law. A failed test cancels the product when averaged over the swaps. We give the conditional probability estimate needed for this reasoning.

Let \(U_l(h)\) be the probability that \(l\) fresh labels have one prescribed parity pattern of weight \(h\). For \(l/n\) in a compact positive interval and \(h\le c_2 n\) of compatible parity, there is a fixed \(c_3>0\) such that
\[
 c_3\le U_l(h+2)/U_l(h)\le1 .
\]
In a sequence with the prescribed pattern, switch the first occurrence of either of two specified even labels to the other label. This bijects sequences containing at least one of the two to the pattern with both odd. For a lower bound first restrict \(h\le\min(l,n)/2\). Allocate the \(h\) required occurrences and distribute the remaining pairs as evenly as possible. The counts are uniformly bounded, so this multinomial outcome has probability at least \(e^{-C n}\). Unconditionally the chance of using at most \(\gamma n\) labels is at most \(2^n\gamma^l\). Choose \(\gamma\) sufficiently small and \(c_2<\gamma/2\), also smaller than the minimum of \(l/n\). Conditional on the pattern, at least \(\gamma n/2\) even labels are occupied except with exponentially small probability. Symmetry gives the claimed lower bound.

After a revealed prefix of tested pairs, the current weight \(h\) is at most \(2c_1 n/t\). In a candidate next pair let \(R'\) count draws hitting an odd prefix label or an earlier draw in this pair. The resulting weight lies between \(h+2t-2R'\) and \(h+2t\). Choose \(c_1\) small enough to keep \(l\), the remaining length, in the preceding range and all weights below \(c_2n\). Thus the completion probability lies between \(U_l(h+2t)\) and \(c_3^{-R'}U_l(h+2t)\). On unconditional fresh draws the multiplier has mean at most
\[
 [1+(c_3^{-1}-1)(h+2t)/n]^{2t}=O(1).
\]
By Bayes' rule every test fails with conditional probability at least \(c\varepsilon\), uniformly over earlier labels. Iteration proves \eqref{eq:swap}.

For large \(n\), \(b_*>0\), \( (z^t/b_*)^p\le e^{C T}\) and \(n/\tau\le e^{CT}\). If \(\varepsilon>C_1t^2T/n\) for large enough \(C_1\), Markov's inequality gives \(\Pr(|L|\ge b_*)\le\tau/(nM)\). Otherwise extend the signs to repeated tuples with arbitrary symmetric signs. Denote this function by \(g\). The unrestricted swap failure probability is now \(\eta\le\varepsilon+O(t^2/n)\).

For two labels \(i,j\), take the majority value of \(g(i,U)g(j,U)\) over a fresh iid tail \(U\). Its error averaged over \(i,j,U\) is at most \(\eta\), because disagreement with an independent copy dominates majority error. Choose an anchor \(j\) with mean error at most \(\eta\) and let \(d_i\) be the resulting signs. Then \(d_i g(i,U)\) and \(d_{i'}g(i',U)\) disagree with probability at most \(2\eta\). By symmetry, replacing the entries of an iid tuple independently one at a time changes \(g(i_1,\ldots,i_t)\prod_j d_{i_j}\) with total probability at most \(2t\eta\). Its majority is therefore a constant with error at most \(2t\eta\). Conditioning on distinct entries costs a bounded factor. Flipping input signs and possibly the overall sign preserves the law of \(|L|\). Hence we can assume the negative family \(\mathcal A\) has density \(e\le C T^4/n\). This argument is related to direct sum testing [13].

\subsection{A mixed moment localizes the relevant magnetization}

Let \(N=J^{-1}\sum_{S\in\mathcal A}\chi_S(X)\), so \(L=K_t((n-\sum X_i)/2)-2N\). For even \(q\) with \(T\le q<T+2\), we claim
\begin{equation}\label{eq:mixed}
 \E N^q L^{p-q}\le C e^{Ct}\,(C T^4/n)^q z^{pt}/M .
\end{equation}
On \(\mathcal E\) require the first \(q\) tuples to belong to \(\mathcal A\), dropping the other signs in absolute value. For each such tuple the previous completion argument applies with \(h\le qt\) and \(t\) fresh draws. More precisely, if \(R'\) counts hits in this tuple, the conditional probability of membership is at most
\[
 \E[\mathbf1_{\mathcal A}c_3^{-R'}]
 \le (C T^4/n)^{1-1/a_0}
 \left[1+c_3^{-a_0}(qt+t)/n\right]^{t/a_0}
 \le C' T^4/n .
\]
Here the expectation is on unrestricted draws, membership requires distinct entries and \(a_0=c_4\ln n\) with \(c_4>0\) so small that \(c_3^{-a_0}\le n^{1/4}\). The denominator of the conditional probability is at least the minimal completion probability. We used H\"older's inequality, \(t(qt+t)=O(T^3)\), and \(q<p\). Iteration and \(D^{-p}\le e^{Ct}\) prove \eqref{eq:mixed}. Increasing \(C_2\), Markov gives
\[
 \Pr\{|L|\ge b_*,\ |N|>C_2 z^t T^4/n\}\le\tau/(nM).
\]

Call a label heavy if more than \(\xi J/n\) negative sets contain it, for a small fixed \(\xi>0\). Write \(H\) for the heavy labels, \(h=|H|\le nte/\xi=O_\xi(T^5)\), \(n'=n-h\), and \(u\) for the mean of the other signs. By simultaneous negation we may work on \(u\ge0\) and double the estimate. Outside the exceptional event, \(|L|\ge b_*\) implies \(|K_t|\ge z^t(1-O(T^4/n))\). The bound near zero from Section~\ref{uniform-approximation-of-the-two-scalar-scores} excludes small absolute magnetization. Elsewhere Lemma 2 gives \(|K_t|\le|\bar X|^t e^{O(t^2/n)}\). As \(|u-\bar X|\le 2h/n\), we must have \(u\ge z-W_0/n\), with \(W_0=C_3 T^5\) sufficiently large. By the tangent bound on \(I\), the probability of \(u>z+W_0/n\) is at most \(M^{-1}\exp(hI(z)-\beta n' W_0/n)\le\tau/(nM)\). In the remaining band \(L>0\) on the event in question by positivity of \(K_t\) and the bound on \(N\).

\subsection{Removing higher degrees on a slice}

Fix the heavy signs and a light mean \(u\) in this band. Let \(e_0\) be the fraction of all sets that are negative and contain no heavy label. For each heavy \(i\), let \(d'_i\) be the average table sign over sets whose only heavy label is \(i\). Expand \(L\) as the all-positive sum over light-only sets plus a perturbation. The first sum is constant on the slice. In the perturbation the coefficients before division by \(J\) are \(-2\) on negative light-only sets, and signs on sets touching \(H\). Expand each light sign about \(u\). We obtain
\begin{equation}\label{eq:slice}
 \frac n\tau(L-u_*)=
 v-hz+\sum_{i\in H}d'_i X_i-\frac{2z}t n e_0 + Z+Y+o(1),
 \qquad v=n'(u-z),
\end{equation}
where \(Z\) is the scaled linear part of the perturbation and \(Y\) collects scaled degrees at least two.

For the constant terms the light-only positive sum is
\(\binom{n'}t K_t^{(n')}((1-u)n'/2)/J\). Its prefactor equals \(1-th/n+O((th/n)^2)\) by counting pairs of heavy hits. Lemma 2 and expansion at \(z\) give the polynomial itself as
\[
 u_*+\tau(u-z)+
 z^t O\big((t^2+tW_0)^2/n^2+t^2h/n^2\big).
\]
The negative correction is \(-2 e_0 u^t\). A specified single-heavy sum contributes \( (t/n)(1+O(th/n))d'_i X_i u^{t-1}\). All terms with at least two heavy labels have total constant part at most \(u^t O((th/n)^2)\), by summing \(\binom tk (h/n)^k u^{-k}\) over \(k\ge2\). Replacing \(u\) by \(z\) in first-order corrections costs a relative \(O(tW_0/n)\) on their absolute bounds. After scaling, the total error is \(O_\xi(T^{12}/n)=o(1)\), including replacement of \(n(u-z)\) by \(v\).

We give bounds on both random parts. Put \(b_j=\#\{S\in\mathcal A:S\cap H=\varnothing,\,j\in S\}\). The absolute coefficient of \(X_j-u\) in \(Z\) is at most
\[
 C\left(\frac{n b_j}{tJ}+\frac{t h}{n}\right).
\]
The second term follows by conditioning a uniform set to contain \(j\), then summing the weighted probabilities of one or more heavy hits with weights \(u^{-k}\). Since \(b_j\le\xi J/n\) and \(\sum b_j=t e_0 J\), the sum of squared coefficients is at most \(C(\xi ne_0/t+t^2 h^2/n)\). To bound a centered linear statistic on a slice, reveal coordinates in decreasing absolute coefficient order. Couple the two possible continuations by swapping the current sign with a uniform opposite sign among later coordinates. Both branches have the correct uniform law, and their conditional means differ by at most four times the current absolute coefficient. With a forced sign the difference is zero. Hoeffding's lemma for this martingale gives
\begin{equation}\label{eq:lin}
 \E[\exp(2\beta(Z-2z n e_0/t))\mid u,X_H]\le C
\end{equation}
by first taking \(\xi\) sufficiently small, then \(n\) large. The constants in front of \(\xi ne_0/t\) are independent of \(\xi\).

For \(Y\), temporarily give the light signs independent means \(u\). Normalize the perturbation by \(u^t\) and write \(a_U\) for the coefficient of \(\prod_{j\in U}(X_j-u)\) at degree \(l=|U|\ge2\). Then
\[
 \max_{|U|=l}|a_U|\le(Ct/n)^l,\qquad
 \sum_{|U|=l}|a_U|\le (Ct)^l C(e_0+th/n).
\]
Indeed the chance of including \(U\) is at most \((t/n)^l\), and conditional on inclusion the mean weight \(u^{-|S\cap H|}\) is bounded by \((1+C h/n)^t\). Without conditioning, the weighted fraction of sets hitting \(H\) is \(O(th/n)\). Each set contributes to at most \(\binom tl\) coefficients, with an additional factor \(u^{-l}\).

For even \(q'\ge2\) the \(L^{q'}\) norm of a degree-\(l\) homogeneous sum on independent centered signs is bounded by
\((2\sqrt{q'-1})^l(\sum a_U^2)^{1/2}\). Indeed replace each centered variable by its difference with an independent copy, using conditional Jensen and multilinearity. Conditional on the absolute differences the signs are fair. The usual cube inequality follows by iterating
\[
 \left(\frac{|a+b|^{q'}+|a-b|^{q'}}{2}\right)^{2/q'}
 \le a^2+(q'-1)b^2
\]
and the triangle inequality in \(L^{q'/2}\). The scalar inequality follows by binomial expansion at even \(q'\).
Choose \(q'\) even within two of \(C_4 W_0\). Since \(u^t/z^t=1+o(1)\), summing the resulting geometric series gives
\[
 \|Y\|_{q'}\le C\frac nt\sqrt{e_0+th/n}
 \sum_{l\ge2}(Cq't^2/n)^{l/2}
 =O_\xi(T^9/\sqrt n)=o(1).
\]
Conditioning on the slice costs \(O(\sqrt n)\) in probability by Stirling at its mean. Thus the conditional probability of \(|Y|>1\) is at most \(C\sqrt n\,2^{-q'}\) for large \(n\). The whole band has probability at most \(M^{-1}e^{O(W_0)}\) by the same tangent estimate. Taking \(C_4\) large enough makes the unconditional loss at most \(\tau/(nM)\).

\subsection{Integration}

For \(y\ge0\) put \(q_y=-\ln n/\ell+y\), \(w=q_y+hz-\sum_{i\in H}d'_iX_i\). By \eqref{eq:slice}--\eqref{eq:lin}, on the retained event the conditional probability of \(L\ge b_*+\tau y/n\) is bounded above by \(\min(1,C e^{2\beta(v-w)})\). Here we bound the intersection with the retained event, without conditioning the linear estimate on its occurrence. The slice probability is at most \(C n^{-1/2}M^{-1}e^{hI(z)-\beta v}\) by Stirling and convexity. Summing over the mesh of step two costs at most \(C'e^{-\beta w}\) after removing the factors independent of \(v\), by two geometric series. The independent heavy signs cost at most one since
\[
 e^{hI(z)-\beta hz}\prod_{i\in H}\cosh(\beta d'_i)
 \le e^{h[I(z)-\beta z+\ln\cosh\beta]}=1 .
\]
Finally \(e^{-\beta q_y}=\sqrt n\,e^{-\beta y}\). The retained probability is at most \(CM^{-1}e^{-\beta y}\). Integrating with step factor \(\tau/n\) and charging at most one on discarded events proves the claimed excess bound. Taking logs introduces an additional \(O((t^2+t\ln n)^2/n^2)=O(t/n)\). Together with the nearest-center lower estimate this proves the classical parity assertion. \(\square\)

\end{document}